\documentclass[11pt,a4paper,twoside,onecolumn]{article}
\usepackage[T1]{fontenc}
\usepackage[width=145mm,height=229mm,centering,headheight=14pt,headsep=18pt,footskip=28pt]{geometry}
\usepackage{newtxtext}
\usepackage{amsmath,amsthm}
\usepackage{newtxmath}
\usepackage[expansion=false]{microtype}
\usepackage{booktabs,xcolor,fancyhdr}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[font=small,labelfont=bf,labelsep=period,margin=1em]{caption}
\definecolor{ink}{HTML}{213E58}
\definecolor{copper}{HTML}{99451C}
\definecolor{CrossRef}{HTML}{174A82}
\definecolor{CitationGreen}{HTML}{006051}
\definecolor{ExternalLink}{HTML}{78283A}
\definecolor{ProofLink}{HTML}{633B85}
\usepackage[colorlinks=true,pdfencoding=auto]{hyperref}
\hypersetup{pdfauthor={Samuil Petkov},pdftitle={Perfect Play with 68 Copies of a Bound-Entangled Two-Qutrit State},
pdfsubject={Quantum games and bound entanglement},
pdfkeywords={MSC 81P40, MSC 81P15, MSC 81P48, bound entanglement, nonlocal games, quantum pseudo-telepathy, partial transpose},
linkcolor=CrossRef,citecolor=CitationGreen,urlcolor=ExternalLink,filecolor=ProofLink,pdfborder={0 0 0}}
\providecommand{\proofhref}[2]{\href{#1}{\textcolor{ProofLink}{#2}}}

\allowdisplaybreaks[1]
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}
  {-2.4ex \@plus -.5ex \@minus -.2ex}{1.15ex \@plus .2ex}
  {\normalfont\large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}
  {-1.95ex \@plus -.4ex \@minus -.2ex}{.7ex \@plus .2ex}
  {\normalfont\normalsize\bfseries}}
\renewcommand\@seccntformat[1]{\csname the#1\endcsname.\enspace}
\renewcommand\maketitle{%
  \thispagestyle{plain}%
  \begingroup\centering
  {\fontsize{19.5}{23.5}\selectfont\bfseries\@title\par}
  \vspace{13pt}
  {\large\@author\par}
  \vspace{4pt}
  {\small Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France\par}
  \vspace{5pt}
  {\small\@date\par}
  \endgroup\vspace{16pt}}
\makeatother
\renewenvironment{abstract}
  {\begin{list}{}{\leftmargin=1.5em\rightmargin=1.5em\topsep=0pt}
   \item\relax\small\noindent\textbf{Abstract.}\enspace\ignorespaces}
  {\par\medskip\noindent\textit{2020 Mathematics Subject Classification.}\enspace
   Primary 81P40, Secondary 81P15, 81P48.\par
   \smallskip\noindent\textit{Keywords.}\enspace
   Bound entanglement, nonlocal games, quantum pseudo-telepathy, partial transpose.
   \end{list}\vspace{4pt}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\tr}{\operatorname{tr}}
\begin{document}
\title{Perfect Play with 68 Copies of a\\Bound-Entangled Two-Qutrit State}
\author{Samuil Petkov}
\date{21 December 2026}
\maketitle

\begin{abstract}
Each of two players receives a list of positions and chooses one position from that list. The players cannot communicate. They win if their choices differ. We construct lists for which every classical strategy has a positive probability of losing, even with shared randomness. Sharing 68 copies of a fixed bound-entangled two-qutrit state lets the players win on every input pair. The state is invariant under partial transposition. Six product vectors in its kernel determine the measurements on blocks of four copies. By assigning a separate weight to each choice of measurement, we obtain a game with 17 blocks and $1\,377$ answers per player. A second game uses the same state and measurement effects of rank at most one. Lean verifies both constructions.
\end{abstract}

\section{How many copies suffice?}

Alice and Bob must each pick a position from a list without communicating. Can they always pick different positions? For fixed rules, the set of Bob's possible choices meets each of his lists. To avoid collisions, Alice needs a position outside this set on every list. We construct families for which no such set exists.

A finite game with a perfect quantum strategy and no perfect classical one exhibits \emph{quantum pseudo-telepathy}~\cite{BBT,Liu}. A bipartite state is a positive semidefinite matrix of trace one on a tensor product of two finite-dimensional spaces. It is separable if it is a convex combination of product states and entangled otherwise. Transposing the indices of just one party gives its \emph{partial transpose}. A state has positive partial transpose (PPT) if this matrix is positive semidefinite~\cite{Peres}. An entangled PPT state is bound entangled, since local operations and classical communication cannot distil singlets from it~\cite{HHH}. We ask how many copies of such a state suffice for perfect play.

Peres asked whether bound entangled states can violate a Bell inequality~\cite{PeresBell}. V\'ertesi and Brunner gave an example on two qutrits~\cite{VB}, one three-dimensional system for each party. Huff subsequently showed that bound entanglement even permits perfect play in a finite game~\cite{Huff2026}. His selection game uses 964 copies of the Tiles state~\cite{Tiles}. He also gave a 444-copy estimate for the Pyramid state~\cite[Sec.~8.3]{Huff2026}. These counts refer to different states. We reduce the number of copies by changing both the state and the lists.

For each question, assign a positive semidefinite matrix, or \emph{effect}, to each answer. The effects sum to the identity and form a positive operator-valued measure (POVM). For effects $E,F$ and shared state $\sigma$, the answer pair has probability $\tr((E\otimes F)\sigma)$. We draw the questions independently and uniformly.

\newpage
\begin{theorem}\label{thm:main}
There is a rational rank-four state $\rho$ on $\mathbb C^3\otimes\mathbb C^3$, invariant under both partial transposes, for which $\rho^{\otimes 68}$ permits perfect play in the following two games.
\begin{enumerate}
\item In the selection game of Section~\ref{sec:selection}, each player has $17\cdot 3^4=1\,377$ answers. The two question sets $Q_A,Q_B$ have equal cardinality. Every classical strategy loses with probability at least $1/(|Q_A||Q_B|)$.
\item In the support game of Section~\ref{sec:support}, each player has $2^{22\,032}$ questions. The effects have rank at most one. Every classical strategy loses with probability at least $2^{-44\,064}$.
\end{enumerate}
Both strategies use rational effects on local spaces of dimension $3^{68}$ and require no filtering or postselection during play. The classical bounds allow shared randomness and hold for separable strategies as well.
\end{theorem}

The theorem gives an upper bound on the number of copies. The minimum remains open. The classical loss bounds may underestimate the loss of an optimal strategy.

\section{The selection game}\label{sec:selection}

\subsection{Positions and questions}
Write $J=\{0,1,2,3,4,5\}$. A position consists of a block index $k\in\{1,\ldots,17\}$ and a four-letter word $w\in J^4$. To specify a list within a block, choose three of the six possible first letters. For each first letter, choose three possible second letters, and continue for four levels. The resulting tree $t$ has $3^4=81$ leaves. A path $a\in\{1,2,3\}^4$ always uses the increasing order of the three letters at the current node. Write $w(t,a)$ for the word it produces.

The same tree can have different weights for Alice and Bob. Call a triple \emph{good for Alice} if it belongs to
\[
  \mathcal H=\{012,014,025,034,035,123,135,145,234,245\},
\]
where $012$ abbreviates $\{0,1,2\}$. The other ten triples are good for Bob. Two properties of this list will be useful. Every four-element subset of $J$ contains a triple of each kind, as one checks by omitting each of the fifteen pairs of letters in turn. Also, the permutation $(1\,2\,4\,3)$ interchanges the two families. Section~\ref{sec:frames} explains the choice of these ten triples.

For player $s$, let $g_s(t)$ be the smallest number of good triples along any path from the root to a leaf. A block can also be inactive, in which case we set $g_s=-1$. Assign the following weight $p_g$ to a block.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
$g$ & $-1$ & $0$ & $1$ & $2$ & $3$ & $4$\\
\midrule
$p_g$ & $0$ & $1/50$ & $1/25$ & $4/51$ & $1/7$ & $1/4$\\
\bottomrule
\end{tabular}
\end{center}
A question for player $s$ specifies a tree or an inactive slot for each block, subject to
\begin{equation}
 \sum_{k=1}^{17} p_{g_s(t_k)}\ge 1. \label{eq:threshold}
\end{equation}
For instance, thirteen active blocks with $g_s=2$ suffice, since $13\cdot4/51>1$. Applying the permutation above to every node and reordering children accordingly gives a bijection between the question sets.

An answer $(k,a)$ selects $(k,w(t_k,a))$. Naming an inactive block loses immediately. Otherwise the players lose exactly when the selected positions coincide. The available answer labels are the same for every question, which accounts for the factor $17$ in the number of answers.

\subsection{Why a classical rule must fail}

Color each position red or blue. We show that some Alice question has only red positions or some Bob question has only blue positions. We first work inside one block and allow the tree depth to vary.

\begin{lemma}\label{lem:color}
Color the words in $J^d$ red or blue and fix $0\le h\le d$. Either there is an all-red tree of depth $d$ with $g_A\ge h$, or there is an all-blue tree of depth $d$ with $g_B\ge d-h$.
\end{lemma}

\begin{proof}
At depth zero the only word is empty and its color decides the assertion. Suppose the result holds at depth $d$ and consider words of length $d+1$. Each possible first letter gives a coloring of the remaining $d$ letters.

If $h=0$, three first letters admitting all-red subtrees suffice. If there are fewer than three, at least four first letters admit no such subtree. By induction at threshold zero each of these admits an all-blue subtree with $g_B\ge d$. Choose a triple good for Bob among the four first letters and attach the three corresponding subtrees. Every path has at least $d+1$ good triples for Bob.

If $h>0$, apply the induction hypothesis with threshold $h-1$. Three first letters admitting all-blue subtrees with $g_B\ge d+1-h$ suffice, whatever the type of the root. Otherwise at least four first letters admit all-red subtrees with $g_A\ge h-1$. A triple good for Alice among these four supplies the remaining good node on every path.
\end{proof}

For the coloring in block $k$, take $g_A$ as large as possible among all-red trees and $g_B$ as large as possible among all-blue trees, assigning $-1$ if none exists. The lemma gives $g_A+g_B\ge3$ at depth four. Indeed, use $h=g_A+1$ if $g_A<4$. The case $g_A=4$ is immediate. Since the weights increase, the smallest possible sum of weights is bounded below by
\[
 \min\left\{0+\frac14,\ \frac1{50}+\frac17,\ \frac1{25}+\frac4{51}\right\}
 =\frac{151}{1275}.
\]
These three pairs and their reversals exhaust the cases with $g_A+g_B=3$. The sum across the 17 blocks is therefore at least
\begin{equation}
 17\cdot\frac{151}{1275}=\frac{151}{75}>2.\label{eq:gain}
\end{equation}
Thus at least one player can reach the threshold~\eqref{eq:threshold} using trees of the prescribed color.

Given a deterministic strategy, color red precisely the positions Bob ever chooses. We may suppose both players always name active blocks. Bob cannot receive an all-blue list, since his chosen position would be red. Alice must therefore have an all-red list. Whatever she chooses on it, Bob makes the same choice on some input. At least one question pair is lost. Averaging over deterministic strategies gives the stated bound for shared randomness. Measurements on product states produce independent local responses. Convex combinations and limits give the same bound for separable states.

\section{Six product vectors in the kernel}\label{sec:state}

For a perfect quantum strategy, the probability of selecting any given position twice must vanish. We first construct a state with six prescribed zero probabilities, one for each letter of $J$.

Put $r=14/11$. Define two lists of vectors in $\mathbb Q^3$, writing each vector as a column even when we give its coordinates in a row.
\[
\begin{aligned}
 (u_0,u_1,u_2,u_3,u_4)&=\big((1,0,0),(0,-1,r),(r,r,1),(-1,0,r),(0,1,0)\big),\\
 (v_0,v_1,v_2,v_3,v_4)&=(u_0,u_3,u_1,u_4,u_2).
\end{aligned}
\]
The five products $z_j=u_j\otimes v_j$ are mutually orthogonal. Any three vectors from either local list are independent, by direct evaluation of the ten determinants. Thus no nonzero product vector is orthogonal to the five products. Each local factor could account for at most two of the five orthogonalities. Such a set is called an unextendible product basis (UPB)~\cite{Tiles,DiVincenzo2003}.

Write $P=I-\sum_{j=0}^4 z_jz_j^\top/\|z_j\|^2$ for the orthogonal projection onto their four-dimensional complement. We will use one more product in the span of the five. The geometry of these additional products for rank-four two-qutrit PPT states is studied in~\cite{Chen2011}. We use the following coordinates.
\[
\begin{aligned}
 u_5&=\left(-\frac{2472283}{1201872},-\frac{783840915}{380893478},1\right),\\
 v_5&=\left(-\frac{484234531}{235566912},-\frac{783713711}{381155320},1\right).
\end{aligned}
\]
Substitution gives $P(u_5\otimes v_5)=0$. This identity only requires rational arithmetic.

We next change the geometry of the six local vectors. Set
\[
 R=\begin{pmatrix}120&-54&26\\0&-107&-42\\0&0&130\end{pmatrix},
 \qquad G=(R^{-1})^\top,\qquad
 D=(G\otimes G)P(G\otimes G)^\top,\qquad \rho=D/\tr D.
\]
The matrices $P$ and $D$ are positive semidefinite of rank four. Each summand defining $P$ is invariant under either partial transpose. Since $G$ is real, the same holds after conjugation by $G\otimes G$. For $x_j^A=Ru_j$ and $x_j^B=Rv_j$, the identity $G^\top R=I$ gives
\begin{equation}
 \rho(x_j^A\otimes x_j^B)=0,\qquad j\in J. \label{eq:zeros}
\end{equation}
The players receive copies of $\rho$ directly. The matrix $G$ enters the definition of the state only.

\section{A measurement on seventeen blocks}\label{sec:frames}

\subsection{Dual bases and the ten good triples}

We need operators on a block of four copies whose range depends on the selected word. We first give the estimate for one copy. Fix a player $s$ and a triple $T$. For $j\in T$ write $x_j=x_j^s$ and let $y_j$ be the dual basis, so $x_i^\top y_j=\delta_{ij}$. Put $w_j=b/\|x_j\|^2$ and
\[
 F=\sum_{j\in T}w_jx_jx_j^\top,\qquad
 F^{-1}=\sum_{j\in T}w_j^{-1}y_jy_j^\top.
\]
\begin{samepage}\noindent For the choices below, both matrices are bounded above by $\gamma I$ in the positive semidefinite order.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lll@{}}
\toprule
Triple for the chosen player & $b$ & $\gamma$\\
\midrule
Good & $979/1000$ & $\gamma_1=1861/1000$\\
Other & $1283/500$ & $\gamma_0=1863/500$\\
\bottomrule
\end{tabular}
\end{center}\end{samepage}
The smaller value of $\gamma$ for good triples explains the distinction in Section~\ref{sec:selection}. We can verify both bounds by rational arithmetic. For each of the 20 triples on each side, form the matrix $X$ with the three $x_j$ as columns, take the columns of $X^{-\top}$ as the $y_j$, and check the leading principal minors of $\gamma I-F$ and $\gamma I-F^{-1}$. All three are positive in each case. The same bounds hold if we exchange $x_j$ with $y_j$ and invert the weights.

\subsection{Why four copies form a block}

Arrange the four copies in a square with cells $(i,j)\in\{0,1\}^2$, ordered by rows. For a tree and a path $a$, take the vector pair $(x,y)$ and weight $w$ of the chosen letter at each successive node. Alice exchanges $x$ and $y$ and replaces $w$ by $1/w$ in the second row. Bob does this in the second column. Let $X_a$ and $Y_a$ be the tensor products of the resulting first and second vectors, respectively, and $W_a$ the product of the resulting weights.

Write $x_{ij},y_{ij}$ for the two local vectors at cell $(i,j)$ before exchanging any pairs. The four tensor products below list the factors in the order $00,01,10,11$. The letters can depend on the path, and each player uses their own vectors.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Player & $X_a$ & $Y_a$\\
\midrule
Alice & $x_{00}\otimes x_{01}\otimes y_{10}\otimes y_{11}$ &
        $y_{00}\otimes y_{01}\otimes x_{10}\otimes x_{11}$\\
Bob   & $x_{00}\otimes y_{01}\otimes x_{10}\otimes y_{11}$ &
        $y_{00}\otimes x_{01}\otimes y_{10}\otimes x_{11}$\\
\bottomrule
\end{tabular}
\end{center}
For equal paths $X_a^\top Y_a=1$. Distinct paths first differ at a common node where two different letters are chosen, so $X_a^\top Y_{a'}=0$ for $a\ne a'$. We obtain dual bases of dimension $3^4=81$.

Now suppose both players select the same word, possibly along paths in different trees. Alice's $X_a$ has the original vectors $x^A$ along the first row and her $Y_a$ has them along the second. Bob's two products have the original vectors $x^B$ along the first and second columns, respectively. Each of the four possible pairs of products therefore contains a cell with the original vectors for the same letter. By~\eqref{eq:zeros}, $\rho^{\otimes4}$ annihilates each pair. By linearity this remains true for any vector in Alice's span of $X_a,Y_a$ paired with any vector in Bob's corresponding span.

\subsection{The cost of a path}

Form $F_*=\sum_a W_a X_aX_a^\top$. Its inverse is $\sum_a W_a^{-1}Y_aY_a^\top$. For a tree with $g=g_s(t)$, both operators are bounded by $M_g I$, where
\[
 M_g=\gamma_1^g\gamma_0^{4-g}.
\]
To see this, group the leaves by first letter. Each term in the sum at the root is the tensor product of a positive rank-one matrix and a subtree operator. Replacing the subtree operators by their common upper bound times the identity costs at most the factor $\gamma_1$ or $\gamma_0$ at the root. Repeating down the tree gives the largest product along a path. Since $\gamma_1<\gamma_0$, the largest product occurs at a path with the fewest good triples.

Following Huff's polarization argument~\cite{Huff2026}, define
\[
 L_a^\pm=\frac{W_a}{4}(X_a\pm W_a^{-1}Y_a)(X_a\pm W_a^{-1}Y_a)^\top,
 \qquad P_\pm=\sum_a L_a^\pm .
\]
Duality gives $4P_\pm=F_*+F_*^{-1}\pm2I$, hence $P_+-P_-=I$. The spectrum of $F_*$ lies in $[1/M_g,M_g]$, so
\begin{equation}
 P_+\preceq\left(\frac12+\frac{M_g+M_g^{-1}}4\right)I
 \preceq p_g^{-1}I. \label{eq:cap}
\end{equation}
The last comparison follows on substituting the five pairs $(M_g,p_g)$ for $0\le g\le4$. The weight thus depends on the number of good triples along a least favorable path. Using just $g\ge2$ in Lemma~\ref{lem:color} would give a simpler variant. One player could use 13 such blocks among 25, each with weight $1/13$, for a total of 100 copies. Equation~\eqref{eq:gain} is what allows us to reduce this count to 68.

\subsection{Completing the measurement}

Fix a question. Write $p_k$ for the weight of block $k$, $\alpha=1/\sum_k p_k$, and $c_k=\alpha p_k$. By~\eqref{eq:threshold}, $\alpha\le1$. For each active block use its own $P_+$ and $L_a^\pm$ to set
\begin{align*}
 R_k&=\frac{I-p_kP_+}{1-p_k},&
 C_{k,a}&=\frac{p_k}{1-p_k}L_a^-,&
 A_{k,a}&=(1-\alpha)C_{k,a}+c_kL_a^+ .
\end{align*}
For an inactive block take $R_k=I$ and $A_{k,a}=C_{k,a}=0$. Both $A_{k,a}$ and $C_{k,a}$ are positive semidefinite. Their ranges on active blocks lie in the span of $X_a$ and $Y_a$. By~\eqref{eq:cap} and $P_+-P_-=I$,
\begin{equation}
 0\preceq R_k\preceq I,\qquad
 \sum_a C_{k,a}=I-R_k,\qquad
 \sum_a A_{k,a}=I-R_k+c_kR_k. \label{eq:residual}
\end{equation}

Write $R_{<k}$ and $R_{>k}$ for the tensor products over the blocks before and after $k$, with the empty product equal to one. The effect for reporting $(k,a)$ is
\begin{equation}
 E_{k,a}=R_{<k}\otimes A_{k,a}\otimes R_{>k}
       +R_{<k}\otimes C_{k,a}\otimes(I_{>k}-R_{>k}). \label{eq:report}
\end{equation}
Both summands are positive. Summing over paths and using~\eqref{eq:residual} gives
\[
 \sum_a E_{k,a}=R_{<k}\otimes(I-R_k)\otimes I_{>k}
     +c_k\bigotimes_{\ell=1}^{17}R_\ell.
\]
On summing over $k$, the first terms telescope to $I-\bigotimes_\ell R_\ell$. The second terms supply precisely the missing product, since $\sum_k c_k=1$.

These effects have rational entries. Inactive answers have zero effect. A collision on an active block has zero probability by the row and column argument, since every summand in~\eqref{eq:report} acts on that block through $A_{k,a}$ or $C_{k,a}$. This proves perfect play in the selection game. Its classical bound shows that $\rho^{\otimes68}$ is entangled. If $\rho$ were separable, its tensor powers would be separable as well. Together with partial-transpose invariance, this proves that $\rho$ is bound entangled.

\section{A game defined by the support of the measurements}\label{sec:support}

A second way to specify a game is to declare an answer pair winning exactly when it has positive probability under a chosen quantum strategy. This set of pairs is the \emph{support} of the strategy. Perfect quantum play is then automatic. The point is to rule out classical choices that stay in the support for every pair of questions.

Give each player the set of all red and blue colorings of the $17\cdot6^4=22\,032$ positions as possible questions. The two questions need not be equal. For each coloring $c$, choose once and for all one of the monochromatic lists guaranteed by Section~\ref{sec:selection}. If it is Alice's list, use her selection measurement and label its outcomes by red positions. If it is Bob's list, use his measurement and label its outcomes by blue positions. On the other side use a fixed coordinate basis measurement without labels.

Refine each nonzero effect into a sum of positive rational multiples of rank-one rational matrices, retaining any position labels. This can be done by symmetric elimination over the rationals. A positive diagonal pivot gives a rank-one summand and a positive semidefinite Schur complement. If no such pivot exists, positivity forces the remaining matrix to vanish. Each refined effect is bounded above by its original effect, so a collision between matching position labels still has probability zero. Taking the disjoint union of the outcome sets for all questions and inserting zero effects where necessary gives a fixed finite answer set for each player.

Consider deterministic answers to all these questions. An answer with zero effect already loses. Otherwise color a position red if Bob chooses an outcome with that label on at least one of his questions, and blue otherwise. Call the resulting coloring $c_*$. Bob's measurement for $c_*$ cannot be the one with blue labels, since the label of his chosen outcome would then be both red and blue. Thus Alice's measurement for $c_*$ has red labels. Her answer coincides in label with one of Bob's answers and that pair lies outside the support. Under uniform questions this costs at least $2^{-44\,064}$ in winning probability. Averaging proves the bound for arbitrary shared randomness and completes the proof of Theorem~\ref{thm:main}.

\section{Scope of the proof}

Huff's five-vector construction uses all triples and a common integer threshold $L$. It takes $2L-1$ four-copy blocks~\cite[Sec.~8.3]{Huff2026}. In that construction the choice $L=56$ gives 444 copies. Even a proof that $L\ge56$ throughout that class would leave open the minimum copy count for other games. Our game uses a sixth kernel product and different weights, so it falls outside the class.

The selection and support games in Theorem~\ref{thm:main} correspond to the following declarations in \texttt{IcoGame.lean}, checked with Lean~4.31.0.
\begin{itemize}
\item \texttt{selection\_bound\_entanglement\_68} gives the score and the classical bound for the selection game. Its proof uses \texttt{formula\_perfect\_68} for the explicit measurements.
\item \texttt{support\_bound\_entanglement\_68} gives the support game. The definition \texttt{GameOn} requires each nonzero effect to be a rational multiple of a rank-one matrix, with zero effects allowed for padding.
\end{itemize}
\noindent The proof checks the rational matrix bounds and the coloring argument, including the sum in~\eqref{eq:gain}. Both statements also quantify the obstruction to distillation. Apply separable filters to any number of copies of the shared state. For any two-qubit output $B$ of positive trace, its fidelity with the singlet $\psi^-=(|01\rangle-|10\rangle)/\sqrt{2}$ satisfies $\langle\psi^-|B|\psi^-\rangle/\tr B\le 1/2$.

The \proofhref{https://github.com/SamPetkov/quantum-game-68}{companion repository} contains the Lean sources, rational certificates and Python verification code. All five library modules passed kernel replay. The two declarations use only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The rank of the state follows from the projector construction in Section~\ref{sec:state}. The Python verifier checks the equality between this projector and the weighted matrix representation used in Lean.

A separate calculation in \texttt{UPBSharpness.lean} treats a real parametrization of the five-vector problem. It proves matrix inequalities and an integer threshold implication. Reducing arbitrary complex orthogonal UPBs to those parameters and identifying the quantity optimized by the five-vector protocol are separate mathematical steps outside that formalization. Neither is used in the two existence proofs here.

\section*{Acknowledgements}
The construction builds on Huff's selection games~\cite{Huff2026}. The modules \texttt{BoundGame.lean} and \texttt{PPTCore.lean} adapt his \proofhref{https://github.com/lucashuff/dscdl-quantum/releases/tag/PPTGame-v1.0.1}{MIT-licensed Lean development}. The proof package retains the original license and attribution. Gemini and Codex assisted with the mathematical development, computation, formalization and writing.

\end{document}